\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{^{\top}}
\newcommand{\cD}{\mathcal D}
\newcommand{\rr}{\varrho}

\title[Linked ancestry times]{Linked ancestry times from one community\\ determine the histories of two}
\author{Chris Ozols}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
Two chromosomes are sampled today from a community A, and the ancestry of two linked positions is followed backward in time. Lineages move between A and a second community B, any two lineages in the same community may merge, and a lineage that carries both positions splits by crossover, at a rate proportional to their spacing. The two movement rates, the two merger rates and the crossover rate are unknown functions of time, and the crossover rate is the same function in both communities. We ask whether the joint law of the two ancestry times determines these functions, although nobody from B is sampled. We prove that it does on every bounded time interval $[0,L]$, under the following conditions: the five rates are smooth and strictly positive on $[0,L]$, and the joint law is known exactly, with times after $L$ recorded only as later, for a set of known positive spacings that has a finite accumulation point, possibly zero. The law includes the event that both positions are resolved at the same moment. If the five rates are strictly positive and constant on $[0,L]$, one known spacing is enough. The same holds for piecewise constant rates with finitely many pieces, up to their values at finitely many times. By contrast, the laws of the ancestry time at one position leave a free function, even if pairs from A, from B and from both communities are sampled. The results concern exact laws and not estimation from finite data. All these results have been proved formally in Lean~4, with the law given by explicit formulas. The question and the proofs were found by AI systems, as described in the paper.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{The question}
Two copies of a position in the genome, followed back in time, meet in a common ancestor. We call the time when this happens the \emph{ancestry time} of the position. It tends to be small if the population was small, and large if the ancestors lived in separate communities that rarely exchanged members. At a single position these two influences cannot be told apart: whatever the structure of the population was, there is a freely mixing population of changing size with the same law of the ancestry time of a pair~\cite{MRGBC16}. Crossover gives different positions on the same two chromosomes different ancestry times, and the way in which these times depend on each other carries more information~\cite{CSD25,CGR26}. For one freely mixing population, the mean genetic difference at one position and the covariances of such differences at two linked positions in two diploid individuals determine the history of the size~\cite{Goe26}. We ask what it determines for two communities that exchange members, if both chromosomes come from the first community and nobody from the second one was sampled. The answer decides whether changes in size and changes in movement are confounded in principle, or are only hard to separate because data are limited.

\subsection*{The model}
Time $t\ge0$ runs backward from the present. There are two communities, A and B. A lineage in A moves to B at rate $m(t)$, and a lineage in B moves to A at rate $n(t)$. Every two lineages in the same community merge, at rate $a(t)$ in A and $d(t)$ in B, also if they carry different positions. So $1/a$ and $1/d$ measure the effective sizes of the communities. A lineage that carries both positions splits into two lineages in the same community, one for each position, at rate $r\,q(t)$. Here $r>0$ is the spacing of the two positions, which is known, and the crossover rate $q$ is the same function in both communities. There are no other events. At $t=0$ there are two lineages, both in A, and each carries both positions. Let $T_1$ and $T_2$ be the times when the two copies of the first and of the second position merge.

Fix $L>0$. The \emph{censored joint law at spacing $r$} is the joint law of $(T_1,T_2)$, where a time after $L$ is recorded only as ``later than $L$''. It has a part on $T_1=T_2$, since two lineages that both carry both positions can merge. A \emph{history} is a quintuple $(a,d,m,n,q)$ of functions on $[0,L]$. It is \emph{admissible} if all five functions are smooth (of class $C^\infty$ on the closed interval) and strictly positive on $[0,L]$.

\subsection*{The answer}

\begin{theorem}\label{thm:main}
Let $L>0$, and let $\mathcal S\subset(0,\infty)$ be a set of spacings with a finite accumulation point, which may be zero and need not belong to $\mathcal S$. Consider two histories whose five rates are smooth and strictly positive on $[0,L]$. If, for two chromosomes sampled from A, they have the same censored joint law at every spacing $r\in\mathcal S$, then they are equal on $[0,L]$.
\end{theorem}

\begin{theorem}\label{thm:const}
Let $L>0$. Consider two histories whose five rates are constant and strictly positive on $[0,L]$. If, for two chromosomes sampled from A, they have the same censored joint law at one spacing $r>0$, then they are equal on $[0,L]$.
\end{theorem}

Theorem~\ref{thm:const} extends to piecewise constant rates (Corollary~\ref{cor:steps}). Proposition~\ref{prop:single} shows what one position leaves open: every small smooth change of $m$ can be hidden by changing $n$, $a$ and $d$, even if pairs of all three kinds (both from A, both from B, one from each) are sampled.

\subsection*{Limits of the result}
The data are exact laws. We give no bound for the error if the laws are known only approximately, and the proof extrapolates to large negative spacings, which is unstable. So nothing follows about how much sequence data would be needed. Nothing is claimed about the rates at times beyond $L$. Some condition on $m$ is needed: if $m=0$ on an initial interval, then no lineage is in B during that time, and the values of $n$ and $d$ there have no effect on the data. Theorem~\ref{thm:main} does not cover sets of spacings without a finite accumulation point, such as $1,2,3,\dots$. More than two communities, and a crossover rate that differs between the communities, are not covered either.

\subsection*{What was known}
Cousins, Scally and Durbin~\cite{CSD25} ask ``whether the use of additional information can restore identifiability'' that is lost at a single position. They show that the ancestry times of neighboring positions distinguish a history in which a population splits and later rejoins from a freely mixing population with the same law at each position. When they let both sizes change, they ``found identifiability problems'' and kept the size of the second population constant. The evidence in their supplement (Section 2.4.1) is numerical: in simulations of a split with one later admixture, wrong pairs of sizes reach a likelihood close to that of the true pair. Theorem~\ref{thm:main} does not contradict this, since it concerns exact laws and movement at all times. Collier, Gravel and Ragsdale~\cite{CGR26} show for examples that a statistic of two linked positions separates structured from freely mixing populations ``even when they have the same marginal coalescence time distribution''. Goel~\cite[Theorem~1.1]{Goe26} recovers the continuous size history of one freely mixing population from the mean genetic difference at one position and three covariance curves of such differences at two linked positions, observed in two unphased diploid individuals, with known constant parameters of the mutation model. For a single unphased diploid individual, Goel treats piecewise constant size histories~\cite[Theorem~1.3]{Goe26}. Both results use infinitely many spacings. A model with two communities appears there only as an example in which free mixing fails. The triangular transformation in Section~\ref{sec:neg} is the analogue of~\cite[(2.2)]{Goe26}. Vitalis and Couvet~\cite{VC01} estimate a constant size and immigration rate from one- and two-locus identity measures in an infinite island model. Hobolth, Siri-J\'egousse and Bladt~\cite[Section~4.1]{HSB19} write down the joint law of the two ancestry times in one population of constant size in the form that we use in Section~\ref{sec:model}. Miroshnikov and Steinr\"ucken~\cite{MS17} compute joint laws of tree lengths at two positions from transport equations. Wang et al.~\cite{WMOS20} fit two size histories and one symmetric migration rate to the three laws at one position.

That questions of this kind are open has been said in print. Kim, Mossel, R\'acz and Ross~\cite[Section~6.1]{KMRR15}, who study the recovery of one population from independent ancestry times, list as an open problem: ``Assume we want to estimate a population that is not only changing over time, but also has sub-populations that merge and split, and which may have migration rates between them. Are there analogs of our results in this setting?'' Kamm~\cite[p.~70]{Kam15} writes that conditions for identifiability ``are lacking for multiple populations, and for the sampling probability at two loci''. Spence et al.~\cite[Section~5]{SSTS18} write about coalescent hidden Markov models, which use linked positions: ``While there has been some work on how accurately demographic history can be inferred directly from genealogies, in the more realistic coalescent-HMM setting even the basic question of whether demographic models are statistically identifiable is unanswered.'' (We have left out two references.) The first quotation is about sample sizes for independent times, the second about allele counts, and the third about sequence data. Theorem~\ref{thm:main} answers none of them as stated. It settles the underlying question of uniqueness for two communities if the joint laws of the ancestry times are given.

\subsection*{Idea of the proof}
The law at spacing $r$ is an entire function of $r$, so it is also known for negative $r$. As $r\to-\infty$, the states without a split dominate, and one can read off the crossover rate and a pair of lineages with extra killing. This gives the laws for pairs that start in AB and BB, which were not sampled. These laws still leave one unknown function. The remaining data give equations for it, which determine it as long as the two communities do not look exactly alike. At a time where they look alike and the histories begin to differ, further identities would hold for every spacing. This is excluded by following the symmetry back to the present, where it would contradict the fact that both chromosomes come from A.

\section{The law of the two ancestry times}\label{sec:model}

\subsection*{One position}
As long as the two copies of a position have not merged, they are in one of the states AA, AB, BB. We index these states by $A,M,B$. With
\begin{equation}\label{eq:Q}
Q=\begin{pmatrix}-(2m+a)&2m&0\\ n&-(m+n)&m\\ 0&2n&-(2n+d)\end{pmatrix},\qquad c=\begin{pmatrix}a\\0\\d\end{pmatrix},\qquad \one=\begin{pmatrix}1\\1\\1\end{pmatrix}
\end{equation}
let $U'=UQ$, $U(0)=I$, and
\[
H=U\one,\qquad F=Uc=-H',
\]
where we used that $Q\one=-c$. The entries of $F$ are the densities of the ancestry time for a pair that starts in AA, AB, BB, and those of $H$ are the probabilities that it is later than $t$. The transition matrix from time $s$ to time $t$ is $U(s)^{-1}U(t)$. Other material on the same lineages has no influence on this pair.

\subsection*{Two positions}
Call a lineage a \emph{double} if it carries both positions and a \emph{single} if it carries one. As long as neither position is resolved, there are two doubles, or a double and two singles, or four singles. The rates do not change if we interchange the two positions or the two copies of a position, and neither does the initial state. So we may identify states that differ by such an interchange. This leaves the $15$ states in Table~\ref{tab:M}, in three blocks that we call $2,1,0$ after the number of doubles.

\begin{table}[ht]
\small
\begin{tabular}{rl@{\qquad}l@{\qquad}l@{\qquad}l@{\qquad}l}
\multicolumn{2}{c}{state}&moves&mergers&splits&resolution\\[2pt]
0&AA&$1\colon2m$&&$3\colon2b$&$a$ (both)\\
1&AB&$2\colon m,\ 0\colon n$&&$5\colon b,\ 6\colon b$\\
2&BB&$1\colon2n$&&$8\colon2b$&$d$ (both)\\[2pt]
3&A;\,AA&$6\colon m,\ 4\colon2m$&$0\colon a$&$9\colon b$&$2a$\\
4&A;\,AB&$7\colon m,\ 5\colon m,\ 3\colon n$&&$10\colon b$&$a$\\
5&A;\,BB&$8\colon m,\ 4\colon2n$&$1\colon d$&$12\colon b$\\
6&B;\,AA&$3\colon n,\ 7\colon2m$&$1\colon a$&$12\colon b$\\
7&B;\,AB&$4\colon n,\ 6\colon n,\ 8\colon m$&&$13\colon b$&$d$\\
8&B;\,BB&$5\colon n,\ 7\colon2n$&$2\colon d$&$14\colon b$&$2d$\\[2pt]
9&AA$|$AA&$10\colon4m$&$3\colon4a$&&$2a$\\
10&AA$|$AB&$12\colon2m,\ 11\colon m,\ 9\colon n$&$4\colon2a$&&$a$\\
11&AA$|$BB&$13\colon2m,\ 10\colon2n$&&&$a+d$\\
12&AB$|$AB&$13\colon2m,\ 10\colon2n$&$5\colon a,\ 6\colon d$\\
13&AB$|$BB&$12\colon2n,\ 11\colon n,\ 14\colon m$&$7\colon2d$&&$d$\\
14&BB$|$BB&$13\colon4n$&$8\colon4d$&&$2d$
\end{tabular}
\medskip
\caption{States with two unresolved positions. Block 2: the places of the two doubles. Block 1: the place of the double, then those of the two singles, which carry different positions. Block 0: the two pairs of singles, one pair for each position. An entry $j\colon\omega$ is a transition to state $j$ at rate $\omega$, and $b=rq$. The last column is the total rate at which a position is resolved. In states 0 and 2 both positions are resolved together.}
\label{tab:M}
\end{table}

Let $M_r$ be the $15\times15$ matrix with these rates. Its diagonal entries are minus the total rate, including that of resolution. A column $y$ on the 15 states is written $(y_0,y_1,y_2\mid y_3,\dots,y_8\mid y_9,\dots,y_{14})$. Let $P_r(t)$ be the row of the probabilities that the process is in one of these states at time $t$. Then
\begin{equation}\label{eq:P}
P_r'=P_rM_r,\qquad P_r(0)=e_0,
\end{equation}
where $e_j$ is the row that is $1$ in state $j$ and $0$ elsewhere. We write $P_r=(P_{r,2},P_{r,1},P_{r,0})$ for its three blocks.

For a column $y=(y_A,y_M,y_B)\T$ let
\begin{equation}\label{eq:N}
Ny=\bigl(0,0,0\bigm|ay_A,\tfrac a2y_M,0,0,\tfrac d2y_M,dy_B\bigm|ay_A,\tfrac a2y_M,\tfrac12(ay_B+dy_A),0,\tfrac d2y_M,dy_B\bigr)\T .
\end{equation}
This is the rate at which the first position is resolved and the second is not, multiplied by the value of $y$ at the state of the remaining pair. The factors $\frac12$ appear because the two orientations of a state have the same probability. So for $0<s<t<L$
\begin{equation}\label{eq:law}
\begin{aligned}
D_r(t)&=P_{r,2}(t)\,c(t), & g_r(s,t)&=P_r(s)N(s)U(s)^{-1}F(t),\\
g_r^L(s)&=P_r(s)N(s)U(s)^{-1}H(L), & \pi_r&=P_r(L)(1,\dots,1)\T
\end{aligned}
\end{equation}
are, in this order, the density of the law on $T_1=T_2$, the density of $(T_1,T_2)$ at $(s,t)$ and at $(t,s)$, the density of $T_1$ at $s$ on the event $T_2>L$ (and the same with $T_1$ and $T_2$ interchanged), and the probability that both times are later than $L$. These functions are continuous, so two censored joint laws are equal if and only if the functions in~\eqref{eq:law} are.

\begin{theorem}\label{thm:exist}
Let $L>0$. Admissible histories exist. For every admissible history there are smooth solutions on $[0,L]$ of $U'=UQ$, $U(0)=I$, of $V'=-QV$, $V(0)=I$, and of~\eqref{eq:P} for every $r>0$.
\end{theorem}

\begin{proof}
Constant positive functions form an admissible history. The rest is the standard theory of linear differential equations with smooth coefficients, which also gives uniqueness.
\end{proof}

Since $(UV)'=0$, we have $V=U^{-1}$, as used in~\eqref{eq:law}.

The coefficients of~\eqref{eq:P} are affine in $r$. So~\eqref{eq:P} defines $P_r(t)$ for all complex $r$, and $P_r(t)$ is an entire function of $r$ for every $t$. We define $D_r$ and $g_r$ for all $r$ by~\eqref{eq:law}.

\subsection*{One position is not enough}
The next statement is a short consequence of the forward equation $U'=UQ$, which is well known. For pairs from one community only, the ambiguity between structure and size is described in~\cite{MRGBC16}. This proposition is not used below.

\begin{proposition}\label{prop:single}
Let $a,d,m,n$ be smooth and positive on $[0,L]$. For every smooth $m_*$ that is uniformly close enough to $m$ there are smooth positive $n_*,a_*,d_*$ on $[0,L]$ such that $(a_*,d_*,m_*,n_*)$ and $(a,d,m,n)$ give the same three functions $F$.
\end{proposition}

\begin{proof}
Consider the initial value problem
\begin{gather*}
U_*'=U_*Q_*,\qquad a_*'=\varphi_A+(2m_*+a_*)a_*,\qquad d_*'=\varphi_B+(2n_*+d_*)d_*,\\
\text{with}\quad\varphi=U_*^{-1}F',\qquad n_*=(\varphi_M-m_*d_*)/a_*,
\end{gather*}
where $Q_*$ is~\eqref{eq:Q} with the new rates and the initial values are $I$, $a(0)$, $d(0)$. For $m_*=m$ it is solved by $U,a,d$ and $n_*=n$, since $F'=U(c'+Qc)$. By continuous dependence there is a solution on $[0,L]$ with $a_*,d_*,n_*>0$ if $m_*$ is uniformly close to $m$. By construction $c_*'+Q_*c_*=\varphi$. So $(U_*c_*)'=U_*\varphi=F'$, and $U_*c_*=F$ because this holds at $t=0$.
\end{proof}

\section{Constant rates and one spacing}\label{sec:const}

\begin{proof}[Proof of Theorem~\ref{thm:const}]
The law determines the functions $D=D_r$, $G(t)=\lim_{t'\downarrow t}g_r(t,t')=P_rNc$ and the density $f=F_A$ of $T_1$ on $(0,L)$, and by continuity their derivatives at $0$. Put $b=rq$. For constant rates, derivatives at $0$ are obtained by applying $Q$ to $c$, or $M_r$ to the columns $Nc$ and $(a,0,d\mid0\mid0)\T$, and reading the first entry. We find
\[
D(0)=a,\qquad G'(0)=2ba^2,\qquad f'(0)=-(2m+a)a,\qquad f''(0)=(2m+a)^2a+2m(na+md).
\]
So $a$, $b$, $m$ and $na+md$ are determined. We divide all rates by $a$ and multiply time by $a$. So we may assume that $a=1$. Then $h=n+md$ is known, and only $d$ is unknown, with $n=h-md$. Let $\equiv$ denote equality up to terms that depend only on $b,m,h$. We claim that
\begin{align}
G'''(0)&\equiv6bm^2(d^2-2d),\label{eq:G3}\\
f'''(0)&\equiv2m^2\bigl((2m-1)d^2+(1+2m-h)d\bigr),\label{eq:f3}\\
D''''(0)-f''''(0)&\equiv b\bigl(m^2((22-32m)d^2+(16h-28-32m)d)+2hmd\bigr).\label{eq:D4}
\end{align}
To check this, let $x=(1,0,d\mid0\mid0)\T$, $y=Nc=(0,0,0\mid1,0,0,0,0,d^2\mid1,0,d,0,0,d^2)\T$ and $\omega=2m+2b+1$. For every column $z$,
\begin{equation}\label{eq:row0}
(M_rz)_0=2mz_1+2bz_3-\omega z_0 .
\end{equation}

\emph{Formula~\eqref{eq:G3}.} The entries $0,1,2,3,4,5,6,9$ of $M_ry$ are $2b$, $0$, $2bd^2$, $-3m-3$, $n$, $md^2$, $n$, $-4m-2$. Hence $(M_r^2y)_0\equiv0$, $(M_r^2y)_1=3b(md^2+n)$ and $(M_r^2y)_3\equiv3mn$. By~\eqref{eq:row0}, $G'''(0)\equiv6bm^2d^2+12bmn$, and $n\equiv-md$.

\emph{Formula~\eqref{eq:f3}.} We have $Qc=(-2m-1,\,h,\,-(2n+d)d)\T$ and $(Q^2c)_A\equiv0$. So $f'''(0)\equiv2m(Q^2c)_M$ with
\[
(Q^2c)_M=-n(2m+1)-(m+n)h-m(2n+d)d\equiv m\bigl((2m-1)d^2+(1+2m-h)d\bigr).
\]

\emph{Formula~\eqref{eq:D4}.} The entries $0,\dots,8$ of $M_rx$ are $-\omega$, $h$, $-(2n+2b+d)d$, $1$, $0,0,0,0$, $d^2$, and the others are $0$. The entries of $M_r^2x$ that we need are
\begin{gather*}
(M_r^2x)_0=(Q^2c)_A+6b+8bm+4b^2\equiv0,\qquad (M_r^2x)_1=(Q^2c)_M-4bh,\\
(M_r^2x)_2=(Q^2c)_B+6bd^2+8bnd+4b^2d,\qquad (M_r^2x)_3\equiv0,\\
(M_r^2x)_4=n,\qquad (M_r^2x)_5=md^2+dh,\qquad (M_r^2x)_6=n+h,\qquad (M_r^2x)_9=4 .
\end{gather*}
It follows that $(M_r^3x)_0\equiv f'''(0)$, $(M_r^3x)_3\equiv3mn$ and
\[
(M_r^3x)_1-(Q^3c)_M\equiv b\bigl((9m-12m^2)d^2+(6mh-9m-12m^2+h)d\bigr).
\]
Since $f''''(0)=2m(Q^3c)_M-(2m+1)f'''(0)$, formula~\eqref{eq:row0} gives
\[
D''''(0)-f''''(0)\equiv2m\bigl((M_r^3x)_1-(Q^3c)_M\bigr)-6bm^2d-2bf'''(0),
\]
and this is~\eqref{eq:D4}.

Now let $\tilde d$ belong to a second history with the same law, and suppose that $\delta=\tilde d-d\ne0$. Put $\sigma=\tilde d+d$. The differences of the right sides of~\eqref{eq:G3}--\eqref{eq:D4} vanish. The first gives $\sigma=2$. Then the second gives $(2m-1)2+1+2m-h=0$, that is, $h=6m-1$. With these values, the third difference divided by $b\delta$ is
\[
m^2\bigl((22-32m)2+16(6m-1)-28-32m\bigr)+2hm=2hm>0,
\]
a contradiction. So $\tilde d=d$, and therefore $\tilde n=n$ and $\tilde q=q$.
\end{proof}

Theorem~\ref{thm:const} extends to rates that change in finitely many steps.

\begin{corollary}\label{cor:steps}
Consider two histories whose five rates are positive and constant on each open interval of some finite partition of $[0,L]$. If they have the same censored joint law at one spacing $r>0$, then they are equal except possibly at finitely many points.
\end{corollary}

\begin{proof}
The values of the rates at finitely many points do not influence the law. So we may assume that all rates are continuous from the right on $[0,L)$, and we show that then the histories are equal on $[0,L)$. By~\eqref{eq:law}, $D_r(t)$ is then continuous from the right, and so is $g_r(s,t)$ if $s$ and $t$ decrease to their values together. So the law determines both functions at all points of their domains with $t<L$. By Theorem~\ref{thm:const}, applied with a smaller $L$, the histories agree near $0$. Let $\Theta=P_rNU^{-1}$, so that $g_r(s,t)=\Theta(s)F(t)$. Near $0$ the rates are constant, and with $b=rq$ and Table~\ref{tab:M} we get
\begin{gather*}
\Theta^{(k)}(0)=\sum_{j=0}^k\binom kj(-1)^{k-j}e_0M_r^jNQ^{k-j},\qquad \Theta'(0)=(2ab,0,0),\\
\Theta''(0)=(\,\cdot\,,-6abm,0),\qquad \Theta'''(0)=(\,\cdot\,,\,\cdot\,,6bm^2(a+d)),
\end{gather*}
with entries that depend only on the rates near $0$ and are therefore common to both histories. So the derivatives of $g_r(s,t)$ in $s$ at $s=0$ successively determine $F_A(t)$, $F_M(t)$ and $F_B(t)$ for all $t\in(0,L)$. Let $s$ be the largest number such that the histories agree on $[0,s)$, and suppose that $s<L$. Then $U(s)$ and $P_r(s)$ are common, and for $t>s$ close to $s$ we have $U(s)^{-1}F(t)=e^{(t-s)Q}c$ with the new constant rates. The limit as $t\downarrow s$ gives $a$ and $d$, and the outer entries $-(2m+a)a$ and $-(2n+d)d$ of the derivative give $m$ and $n$. Finally,
\[
D_r'(s+)=P_{r,2}(s)Qc+a^2P_r(s)_3+d^2P_r(s)_8-2rq\,D_r(s+)
\]
by Table~\ref{tab:M}, and $D_r(s+)\ge aP_r(s)_0>0$. So $q$ is common as well, and the histories agree beyond $s$, a contradiction.
\end{proof}

\section{Large negative spacings}\label{sec:neg}

From now on we consider admissible histories. Let $M_0$ be $M_r$ for $r=0$. By Table~\ref{tab:M}, $M_r=M_0+rqJ$ with
\[
J=\begin{pmatrix}-2I&S&0\\0&-I&T\\0&0&0\end{pmatrix},\qquad
Z=\begin{pmatrix}I&S&\frac12ST\\0&I&T\\0&0&I\end{pmatrix},\qquad
Z^{-1}=\begin{pmatrix}I&-S&\frac12ST\\0&I&-T\\0&0&I\end{pmatrix}
\]
in blocks $2,1,0$. The rows of $S$ are $2e_3$, $e_5+e_6$, $2e_8$, and those of $T$ are $e_9,e_{10},e_{12},e_{12},e_{13},e_{14}$. One checks that $JZ=Z\diag(-2I,-I,0)$. Let $W=Z^{-1}M_0Z$, with blocks $W_{ij}$ for $i,j\in\{2,1,0\}$, where $i$ is the block of the row. Then
\begin{equation}\label{eq:W22}
W_{22}=Q-K,\quad K=\diag(2a,a+d,2d),\qquad (Z^{-1}N)_2=-\Lambda,\quad \Lambda=\diag(a,0,d).
\end{equation}
For the first formula, note that $M_0$ has the block $Q$ from block $2$ to itself, no entries from block $0$ to block $2$, and a block $M_{12}$ from block $1$ to block $2$ with the four entries in the column ``mergers'' of Table~\ref{tab:M}. So $W_{22}=Q-SM_{12}$ and $SM_{12}=K$. For the second, $(Z^{-1}N)_2$ consists of minus the rows $2N_3,\ N_5+N_6,\ 2N_8$ plus the rows $N_9,N_{12},N_{14}$ of~$N$.

Let $p=(u,v,w)$ be the solution of
\begin{equation}\label{eq:p}
p'=p(Q-K),\qquad p(0)=(1,0,0).
\end{equation}

\begin{lemma}\label{lem:tilt}
For $0<t\le L$ we have $u,v,w>0$ and $4uw<v^2$.
\end{lemma}

\begin{proof}
The off-diagonal entries of $Q-K$ are nonnegative, so $p\ge0$. Then $u'\ge-(2m+3a)u$ gives $u>0$, the term $2mu$ in $v'$ gives $v>0$ for $t>0$, and the term $mv$ in $w'$ gives $w>0$. For $\Delta=uw-\frac14v^2$, equation~\eqref{eq:p} gives
\[
\Delta'=-2(m+n+a+d)\Delta-(a+d)uw,\qquad\Delta(0)=0.
\]
The last term is negative for $t>0$. So $\Delta<0$ for $t>0$.
\end{proof}

Let $\tau(t)=\int_0^tq$, and let
\[
\rr=p\Lambda U^{-1}.
\]

\begin{lemma}\label{lem:limits}
As $R\to\infty$, we have
\begin{align*}
e^{-2R\tau(t)}D_{-R}(t)&\to p(t)c(t)&&(0<t\le L),\\
e^{-2R\tau(s)}g_{-R}(s,t)&\to-\rr(s)F(t)&&(0<s<t\le L).
\end{align*}
\end{lemma}

\begin{proof}
For $R\ge0$ let $Y=e^{-2R\tau}P_{-R}Z$. Then
\begin{equation}\label{eq:Y}
Y'=Y\bigl(W-Rq\diag(0,I,2I)\bigr),\qquad Y(0)=e_0Z=(e_A,2e_3,e_9),
\end{equation}
where $e_A=(1,0,0)$. The term with $R$ is a damping. So $Y$ is bounded uniformly in $R$ and $t$, and then the blocks $Y_1$ and $Y_0$ are at most $C(e^{-R\tau(t)}+1/R)$. Hence $Y_2'=Y_2W_{22}+O(e^{-R\tau}+1/R)$, and $Y_2\to p$. Since $P_{-R}=e^{2R\tau}YZ^{-1}$, the first block column of $Z^{-1}$ is $(I,0,0)\T$, and $(Z^{-1}N)_2=-\Lambda$, both claims follow from~\eqref{eq:law}.
\end{proof}

Now let two histories be as in Theorem~\ref{thm:main}. We denote the quantities that belong to the second one by a tilde, and we call a quantity \emph{common} if it is the same for both. For fixed $s<t$ in $(0,L)$ the entire functions $r\mapsto D_r(t)$ and $r\mapsto g_r(s,t)$ are common on $\mathcal S$. Since $\mathcal S$ has a finite accumulation point, they are common for all $r$. Since $pc>0$, Lemma~\ref{lem:limits} gives
\[
\tau(t)=\lim_{R\to\infty}\frac1{2R}\log D_{-R}(t).
\]
So $\tau$ and $q=\tau'$ are common on $[0,L]$. We use $\tau$ as the new time variable and divide the other four rates by $q$. All assumptions remain valid, and it suffices to prove equality in the new variables. So \emph{from now on we assume that $q=1$ in both histories}. By Lemma~\ref{lem:limits} the following are common:
\begin{equation}\label{eq:common}
k=pc,\qquad \rr(s)F(t)\ \ (s\le t),\qquad \ell=\rr F=p\Lambda c,\qquad D_r,\quad g_r\ \ (r\in\R).
\end{equation}
Here we used continuity to include the boundary values. We also note that $\rr H=p\Lambda\one=k$.

\section{Comparison of two histories}\label{sec:compare}

\subsection*{The laws for the pairs that were not sampled}

\begin{lemma}\label{lem:F}
The functions $F_A,F_M,F_B$ are common.
\end{lemma}

\begin{proof}
In this proof all rates and their derivatives are taken at $t=0$. Let $\varphi=c'+Qc$, so that $F'=U\varphi$ and $\varphi_M=na+md$. From $\rr'=(p'\Lambda+p\Lambda'-p\Lambda Q)U^{-1}$ we get
\[
\rr(0)=(a,0,0),\qquad \rr'(0)=(a'-2a^2,\,-2am,\,0).
\]
So $\rr(0)F(t)=aF_A(t)$ and $a=k(0)$ show that $F_A$ is common. Next,
\[
F_A'(0)=a'-(2m+a)a,\qquad \ell'(0)=2aa'-(2m+3a)a^2,
\]
so $m=(\ell'(0)-2aF_A'(0)+a^3)/(2a^2)$ and $a'$ are common. Now $\rr'(0)F(t)$ shows that $F_M$ is common, and so is $\varphi_M(0)=F_M'(0)>0$.

Since $Kc=2\Lambda c$, we have $k'=p(Q-K)c+pc'=p\varphi-2\ell$. Moreover $F_A'=e_AU\varphi$. So $(p-e_AU)\varphi=k'+2\ell-F_A'$ is common. At $t=0$ we have $p-e_AU=0$, $(p-e_AU)'=-e_AK=-2ae_A$ and $(p-e_AU)''=e_A((Q-K)^2-Q^2-K')$. Hence the second derivative of $(p-e_AU)\varphi$ at $0$ is
\[
(8am+8a^2-2a')\,\varphi_A-2m(3a+d)\,\varphi_M-4a\varphi_A' .
\]
Here $\varphi_A=F_A'(0)$ and $\varphi_A'=F_A''(0)+(2m+a)\varphi_A-2m\varphi_M$ are common, and so is everything else except $d$, whose coefficient $-2m\varphi_M$ is not zero. So $d$ is common.

Finally consider $\rr''(0)$. Since $w(0)=w'(0)=0$, $w''(0)=2m^2$, and the entry of $U^{-1}$ in row $A$ and column $B$ is $m^2t^2+O(t^3)$, the last entry of $\rr''(0)$ is $2m^2(a+d)$. Differentiating $\rr F=\ell$ and $\rr H=k$ twice, and using $H'=-F$, we get
\[
\rr''(0)c=\ell''-2\rr'F'-\rr F'',\qquad \rr''(0)\one=k''+2\rr'F+\rr F'\qquad\text{at }t=0.
\]
The right sides are common, because the last entries of $\rr(0)$ and $\rr'(0)$ vanish. The first equation determines the first entry of $\rr''(0)$, and then the second equation determines the middle entry. So all of $\rr''(0)$ is common, and its last entry is positive. Therefore $\rr''(0)F(t)$ shows that $F_B$ is common.
\end{proof}

\subsection*{One unknown function}
By Lemma~\ref{lem:F}, $F$ and $H=\one-\int_0^tF$ are common. For $\varphi=c'+Qc=U^{-1}F'$ and $z=m/a$ we have
\begin{equation}\label{eq:state}
m=az,\qquad n=\frac{\varphi_M}a-dz,\qquad a'=\varphi_A+(2m+a)a,\qquad d'=\varphi_B+(2n+d)d .
\end{equation}
Consider the state $X=(a,d,U,p)$, to which we add $P_r$ for one fixed $r$ if we need it. By~\eqref{eq:Q}, \eqref{eq:P}, \eqref{eq:p} and~\eqref{eq:state},
\begin{equation}\label{eq:X}
X'=\Psi_0(t,X)+\Psi_1(t,X)z,
\end{equation}
where $\Psi_0,\Psi_1$ are smooth for $a>0$ and $\det U\ne0$ and are common. The initial value $X(0)$ is common too, since $c(0)=F(0)$. For an expression that is affine in $z$ when $t$, $X$ and common functions are given, we write $\delta(\cdot)$ for the coefficient of $z$. So
\begin{equation}\label{eq:delta}
\begin{gathered}
\delta m=a,\qquad\delta n=-d,\qquad\delta a'=2a^2,\qquad\delta d'=-2d^2,\\
\delta p'=(-2au-dv,\ 2au+(d-a)v-2dw,\ av+2dw).
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:tool}
Let $0<s<L$, and suppose that the two histories agree on $[0,s]$. Suppose that for some $\eps>0$ an expression $B(t,X)+C(t,X)z$ with smooth common $B$ and $C$, with values in some $\R^j$, is common on $[s,s+\eps]$. If the function $t\mapsto C(t,X(t))$ of the first history does not vanish at $s$, or if it has a nonzero derivative at $s$, then the histories agree on $[s,s+\eps']$ for some $\eps'>0$.
\end{lemma}

\begin{proof}
We may decrease $\eps$. Subtracting the two values of the expression, we get
\[
C(t,X)(z-\tilde z)=B(t,\tilde X)-B(t,X)+(C(t,\tilde X)-C(t,X))\tilde z .
\]
The assumption gives $|C(t,X(t))|\ge c_0(t-s)$ with some $c_0>0$. So the difference $\Delta=X-\tilde X$ satisfies $|z-\tilde z|\le c_1|\Delta|/(t-s)$, and by~\eqref{eq:X} also $|\Delta'|\le c_2|\Delta|/(t-s)$ on $(s,s+\eps]$, with constants $c_1,c_2$. Since $\Delta$ is smooth and vanishes on $[0,s]$, all its derivatives vanish at $s$. Let $j>c_2$ be an integer. Then $\sigma=\sup_{(s,s+\eps]}|\Delta(t)|/(t-s)^j$ is finite, and integration gives $|\Delta(t)|\le c_2\sigma(t-s)^j/j$. So $\sigma\le c_2\sigma/j$, and $\sigma=0$. Thus $X=\tilde X$, and then $z=\tilde z$ on $(s,s+\eps]$. By~\eqref{eq:state} all rates agree.
\end{proof}

If $X$ is common at $s=0$ and $C(0,X(0))\neq0$, the same argument with $|\Delta'|\le c_2|\Delta|$ gives agreement on some $[0,\eps']$. We apply this to $\ell'$. By~\eqref{eq:delta} and $\ell=ua^2+wd^2$,
\begin{equation}\label{eq:C1}
C_1:=\delta\ell'=2ua^3-2wd^3+vad(d-a),
\end{equation}
which is $2a^3>0$ at $t=0$. So the histories agree on some interval $[0,\eps']$. Let $s\in(0,L]$ be the largest number such that they agree on $[0,s]$. \emph{We suppose that $s<L$ and look for a contradiction.}

\subsection*{The first case}
Let $E$ be the span of $H(s)$ and all $F(t)$ with $s\le t<L$. The columns $H(s)=U(s)\one$ and $F(s)=U(s)c(s)$ are linearly independent. Suppose that $\dim E=3$. Then there is $t_0\in(s,L)$ such that $H(s),F(s),F(t_0)$ are independent, and $H(t),F(t),F(t_0)$ are independent for $t\ge s$ close to $s$. The products of $\rr(t)$ with these columns are $k(t)$, $\ell(t)$ and $\rr(t)F(t_0)$, which are common. So $\rr$ is common on some $[s,s+\eps]$, and so is $\rr'=(p'\Lambda+p\Lambda'-p\Lambda Q)U^{-1}$. By~\eqref{eq:delta}, the first and the last entry of $(\delta\rr')U$ are
\begin{equation}\label{eq:rank3}
2ua^2-vad\qquad\text{and}\qquad vad-2wd^2 .
\end{equation}
If both vanish at $s$, then $2ua=vd$ and $2wd=va$, so $4uw=v^2$, which contradicts Lemma~\ref{lem:tilt}. So Lemma~\ref{lem:tool} applies to $\rr'$ and contradicts the choice of $s$.

\subsection*{The second case}
Now let $\dim E=2$. For $t\in[s,L)$ the columns $F(t)$ and $H(t)=H(s)-\int_s^tF$ lie in $E$ and are independent, and $F'(t)\in E$. So there are common smooth functions $\alpha,\beta$ on $[s,L)$ with
\begin{equation}\label{eq:plane}
F'=\alpha H+\beta F,\qquad\text{that is,}\qquad \varphi=c'+Qc=\alpha\one+\beta c,\qquad \alpha=\varphi_M=na+md>0 .
\end{equation}
Hence $\alpha\,p\one=p\varphi-\beta k=k'+2\ell-\beta k$ is common, and so are $p\one$ and $-(p\one)'-k=pK\one=(2u+v)a+(2w+v)d$. The derivative of the last function has the coefficient
\begin{equation}\label{eq:C2}
C_2:=\delta(pK\one)'=(a+d)\bigl((2u+v)a-(2w+v)d\bigr),
\end{equation}
and by expanding one checks that
\begin{equation}\label{eq:C1C2}
C_1=(a^2-d^2)(2ua-vd)+\frac{d^2}{a+d}\,C_2 .
\end{equation}
By Lemma~\ref{lem:tool} and the choice of $s$, the functions $C_1,C_2$ and their first derivatives vanish at $s$. If $2ua=vd$ at $s$, then $C_2=0$ gives $2wd=va$, which contradicts Lemma~\ref{lem:tilt} as before. So~\eqref{eq:C1C2} gives $a=d$ at $s$, and then $C_2=0$ gives $u=w$. Differentiating~\eqref{eq:C1C2} at $s$, we get $a'=d'$. The outer entries of~\eqref{eq:plane} are $a'-(2m+a)a=\alpha+\beta a$ and $d'-(2n+d)d=\alpha+\beta d$, so $m=n$ at $s$. We have shown that
\begin{equation}\label{eq:balance}
a=d,\qquad a'=d',\qquad m=n,\qquad u=w\qquad\text{at time }s .
\end{equation}

This already proves the following special case of Theorem~\ref{thm:main}. We state it because its proof ends here and does not need the next two sections. Its condition on the first history does not change under the change of time in Section~\ref{sec:neg}.

\begin{theorem}\label{thm:off}
Let two histories be as in Theorem~\ref{thm:main}, and suppose that $m(t)\ne n(t)$ or $a'(t)\ne d'(t)$ at every $t\in(0,L)$ with $a(t)=d(t)$, for the first history. Then the histories are equal on $[0,L]$.
\end{theorem}

\section{Two more equations}\label{sec:more}

It remains to exclude~\eqref{eq:balance} in the second case. We now use $D_r$ and $G_r(t)=\lim_{t'\downarrow t}g_r(t,t')=P_rNc$ for a fixed $r>0$. We add $P=P_r$ to the state. Consider the columns
\begin{align*}
\nu&=(1,1,1\mid0\mid0)\T,&\kappa&=(0\mid0\mid a^2,0,ad,0,0,d^2)\T,\\
\chi&=(0\mid a,0,d,a,0,d\mid0)\T,&\psi&=(0\mid0\mid2a,a,a+d,0,d,2d)\T,\\
\iota_1&=(0\mid a^2,0,0,0,0,d^2\mid0)\T,&\iota_0&=(0\mid0\mid a^3,0,0,0,0,d^3)\T .
\end{align*}
By~\eqref{eq:N}, $G_r=P\iota_1+P\kappa$. On $[s,L)$ we have
\begin{equation}\label{eq:three}
\begin{aligned}
(P\nu)'&=-2rP\nu-D_r+P\chi,\\
D_r'&=\alpha P\nu+(\beta-2r)D_r+P\iota_1,\\
(P\kappa)'&=\alpha P\psi+2\beta P\kappa+rP\iota_1-4P\iota_0 .
\end{aligned}
\end{equation}
To see this, apply $M_r$ to the columns. The first equation follows directly from Table~\ref{tab:M}. For the second, in block $2$ we get $Qc+c'-2rc=\alpha\one+(\beta-2r)c$ by~\eqref{eq:plane}, and mergers from block $1$ give $\iota_1$. For the third, note that $\kappa$ is the product of the values of $c$ at the two pairs of singles. In block $0$ the two pairs move and are resolved independently. So $c'+Qc=\alpha\one+\beta c$, applied to each pair, gives $\alpha\psi+2\beta\kappa$. The mergers of singles from different pairs are losses for $\kappa$, and only states $9$ and $14$ contribute, which gives $-4\iota_0$. Splits from block $1$ give $r\iota_1$.

By~\eqref{eq:three}, $\Gamma:=D_r'-(\beta-2r)D_r=\alpha P\nu+P\iota_1$ is common, and so is $\Gamma-G_r=\alpha P\nu-P\kappa$. We differentiate $\alpha P\nu-P\kappa$ with~\eqref{eq:three} and then replace $P\kappa$ by $\alpha P\nu-(\Gamma-G_r)$ and $P\iota_1$ by $\Gamma-\alpha P\nu$. The result is that
\begin{equation}\label{eq:J}
\begin{aligned}
\Xi&:=\bigl(\alpha'-(r+2\beta)\alpha\bigr)P\nu+\alpha P(\chi-\psi)+4P\iota_0\\
&\phantom{:}=(\Gamma-G_r)'+\alpha D_r-2\beta(\Gamma-G_r)+r\Gamma
\end{aligned}
\end{equation}
is common. So $G_r'$ and $\Xi'$ are common, and we compute their coefficients of $z$. By~\eqref{eq:three}, $\delta(P\nu)'=0$. The column $\chi$ is the value of $c$ at the pair of singles in block $1$, and $\psi$ is the sum of the two values of $c$ in block $0$. The function $c'+Qc=\alpha\one+\beta c$ does not contain $z$, moves of the double do not change $\chi$, and the rates of mergers and splits do not contain $z$. So $\delta(P\chi)'=\delta(P\psi)'=0$, and likewise $\kappa$ gives no contribution to $\delta G_r'$. For $\iota_1$ and $\iota_0$ we use~\eqref{eq:delta} and Table~\ref{tab:M}. For example, the coefficient of $G_r'$ in state $3$ is $\delta(a^2)'-3\delta m\cdot a^2=4a^3-3a^3$, and that of $(P\iota_0)'$ in state $9$ is $\delta(a^3)'-4\delta m\cdot a^3=6a^4-4a^4$. We find
\begin{equation}\label{eq:C34}
\begin{aligned}
C_3&:=\delta G_r'=P_{r,1}\,(a^3,\,-a^2d,\,ad^2,\,-a^2d,\,ad^2,\,-d^3)\T,\\
C_4&:=\delta\Xi'=4P_{r,0}\,(2a^4,\,-a^3d,\,0,\,0,\,ad^3,\,-2d^4)\T .
\end{aligned}
\end{equation}
By Lemma~\ref{lem:tool} and the choice of $s$, the functions $C_3,C_4$ and their first derivatives vanish at $s$, and this holds for every $r>0$. We put
\begin{equation}\label{eq:signs}
\begin{aligned}
o&=(1,0,-1)\T,&\xi_1&=(1,1,1,-1,-1,-1)\T,&\xi_2&=(1,0,-1,1,0,-1)\T,\\
\xi_3&=(1,-1,1,-1,1,-1)\T,&\zeta_1&=(1,\tfrac12,0,0,-\tfrac12,-1)\T,&\zeta_2&=(1,-\tfrac12,0,0,\tfrac12,-1)\T .
\end{aligned}
\end{equation}
Since $a=d$ and $a'=d'$ at $s$, we have $C_3=a^3P_{r,1}\xi_3$ and $C_4=8a^4P_{r,0}\zeta_2$ at $s$ up to terms that vanish there together with their first derivatives. So
\begin{equation}\label{eq:vanish}
P_{r,1}\xi_3=(P_{r,1}\xi_3)'=0,\qquad P_{r,0}\zeta_2=(P_{r,0}\zeta_2)'=0\qquad\text{at time $s$, for every $r>0$.}
\end{equation}
Together with~\eqref{eq:balance}, this contradicts the next lemma, and the proof of Theorem~\ref{thm:main} will be complete.

\section{Balance and the further identities}\label{sec:balanced}

\begin{lemma}\label{prop:balanced}
Let $q=1$, let $a,d,m,n$ be smooth and positive on $[0,s]$, $s>0$, and suppose that $a=d$, $m=n$ and $u=w$ at time $s$. Then~\eqref{eq:vanish} does not hold.
\end{lemma}

The rest of this section is the proof. We suppose that~\eqref{eq:vanish} holds. The idea is that~\eqref{eq:vanish} forces the state at time $s$ to be so symmetric in A and B that the rates must be symmetric at all earlier times. Then $p$ is symmetric at time $0$, but $p(0)=(1,0,0)$.

\subsection*{Relations at time $s$}
At time $s$ we have $a=d$ and $m=n$, and Table~\ref{tab:M} gives
\begin{align*}
M_r(0\mid\xi_3\mid0)&=\bigl(2ro\bigm|-(6m+r+\tfrac32a)\xi_3-\tfrac a2(\xi_1+2\xi_2)\bigm|4a\zeta_2\bigr),\\
M_r(0\mid0\mid\zeta_2)&=\bigl(0\bigm|\tfrac r2(\xi_2+\xi_3)\bigm|-(6m+\tfrac92a)\zeta_2-\tfrac32a\zeta_1\bigr),
\end{align*}
where we write columns as rows. So~\eqref{eq:vanish} says that at time $s$
\begin{equation}\label{eq:terminal}
P_{r,1}\xi_3=0,\qquad rP_{r,2}o=\tfrac a4P_{r,1}(\xi_1+2\xi_2),\qquad rP_{r,1}\xi_2=3aP_{r,0}\zeta_1 .
\end{equation}
Both sides are entire functions of $r$, so~\eqref{eq:terminal} holds for all $r\in\R$.

\subsection*{Densities}
For $R>0$ let $Y=e^{-2Rt}P_{-R}Z$ as in~\eqref{eq:Y}, with $\tau(t)=t$. Put $\lambda_2=0$, $\lambda_1=1$, $\lambda_0=2$, and let $E_j(\theta,t)$ be the solution of $\partial_tE_j=E_jW_{jj}(t)$, $E_j(\theta,\theta)=I$. So $Y_2(0)E_2(0,t)=p(t)$. Let $\cD=\{(t,x):0<x<t\le s\}$.

\begin{lemma}\label{lem:dens}
There are bounded functions $f_j(t,x)$, $j=2,1,0$, with values in the rows of block $j$, that do not depend on $R$ and satisfy
\begin{equation}\label{eq:lap}
Y_j(t)=Y_j(0)E_j(0,t)e^{-\lambda_jRt}+\int_0^{2t}f_j(t,x)e^{-Rx}\,dx\qquad(0<t\le s).
\end{equation}
In $\cD$ they are continuous, and along the lines $x-\lambda_jt=\mathrm{const}$ in $\cD$ they satisfy
\begin{equation}\label{eq:transport}
\frac{d}{dt}f_j=\sum_if_iW_{ij},\qquad\text{with}\quad f_j\to\frac1{\lambda_j}p(t_0)W_{2j}(t_0)\ \text{ at the end }(t_0,0)\ \text{ if }j=1,0 .
\end{equation}
\end{lemma}

\begin{proof}
Variation of constants in~\eqref{eq:Y} gives
\begin{equation}\label{eq:duhamel}
Y_j(t)=Y_j(0)E_j(0,t)e^{-\lambda_jRt}+\sum_{i\ne j}\int_0^tY_i(\theta)W_{ij}(\theta)E_j(\theta,t)e^{-\lambda_jR(t-\theta)}\,d\theta .
\end{equation}
If we insert the first term of~\eqref{eq:lap} for $Y_i(\theta)$, the exponent is $-Rx$ with $x=\lambda_i\theta+\lambda_j(t-\theta)$. Since $|\lambda_i-\lambda_j|\ge1$, we may take $x$ as the variable of integration. The result is $\int_0^{2t}\gamma_j(t,x)e^{-Rx}dx$ with a bounded function $\gamma_j$. Consider the equation
\[
f_j(t,x)=\gamma_j(t,x)+\sum_{i\ne j}\int_0^tf_i(\theta,x-\lambda_j(t-\theta))W_{ij}(\theta)E_j(\theta,t)\,d\theta,
\]
where $f_i(\theta,y)=0$ if $y\notin[0,2\theta]$. It has a unique bounded solution, by iteration as for every linear Volterra equation. By Fubini's theorem the right side of~\eqref{eq:lap} then satisfies~\eqref{eq:duhamel}, whose solution is unique. This proves~\eqref{eq:lap}.

The function $\gamma_j$ is continuous off the three lines $x=\lambda_it$. A line of slope $\lambda_j$ other than $x=\lambda_jt$ meets these lines in at most two points. So all iterates are continuous off the three lines, and so is their uniform limit $f_j$. Now let $(t,x)\in\cD$ and follow the line of slope $\lambda_j$ back in time. If $j=1$ or $j=0$, it stays in $\cD$ until it reaches $x=0$ at the time $t_0=t-x/\lambda_j>0$. The only contribution to $\gamma_j(t,x)$ comes from $i=2$ and $\theta=t_0$, because for the other $i\ne j$ we have $\lambda_i\theta+\lambda_j(t-\theta)\ge t$. It is $\lambda_j^{-1}p(t_0)W_{2j}(t_0)E_j(t_0,t)$. If $j=2$, the line is vertical and stays in $\cD$ as long as the time is larger than $x$, and the contributions to $\gamma_2(t,x)$ come from the earlier times $\theta=x$ and $\theta=x/2$. In both cases the integral equation gives~\eqref{eq:transport}.
\end{proof}

\subsection*{Odd parts}
The reflection that interchanges A and B swaps the states in each of the pairs $(0,2)$, $(3,8)$, $(4,7)$, $(5,6)$, $(9,14)$, $(10,13)$ and fixes the states $1$, $11$, $12$. For a row $f$ let $f^-$ be half the difference of $f$ and its reflection. The columns in~\eqref{eq:signs} are odd. The odd rows of block $2$ are determined by their product with $o$, and those of block $1$ by their products with $\xi_1,\xi_2,\xi_3$, because the values of these columns at the states $3,4,5$ form a matrix with determinant $-4$. The matrices $S$, $T$ and $Z$ commute with the reflection, and reflecting $W$ amounts to interchanging $a$ with $d$ and $m$ with $n$. Let $\overline W$ be the matrix $W$ with $a,d$ replaced by $\gamma=\frac12(a+d)$ and $m,n$ by $\mu=\frac12(m+n)$. For $0\le h\le s$ let
\[
\eta(h)=(|a-d|+|m-n|)(s-h),\qquad \bar\eta(h)=\max_{[0,h]}\eta,\qquad I(h)=\int_0^h\bar\eta .
\]
Then $\eta(0)=0$. From now on $C$ denotes constants that do not depend on $h$, $t$ and $x$. Since $W$ is linear in the rates, $|W-\overline W|\le C\eta(s-t)$, and the odd part of $fW$ is $f^-\overline W+O(|f|\,\eta(s-t))$. In particular $(p^-)'=p^-\overline W_{22}+O(\eta(s-t))$, and $p^-(s)=0$ because $u=w$ at $s$. So
\begin{equation}\label{eq:podd}
|p^-(s-h)|\le CI(h)\le C\bar\eta(h),
\end{equation}
and by~\eqref{eq:transport}, along the lines of slope $\lambda_j$ in $\cD$,
\begin{equation}\label{eq:oddtr}
\frac d{dt}f_j^-=\sum_if_i^-\overline W_{ij}+O(\eta(s-t)),\qquad f_j^-(t_0,0)=O\bigl(I(s-t_0)+\eta(s-t_0)\bigr)\ \text{ if }j=1,0 .
\end{equation}

\subsection*{The values at time $s$}
We multiply~\eqref{eq:terminal} for $r=-R$ by $e^{-2Rs}$. The blocks of $e^{-2Rs}P_{-R}=YZ^{-1}$ are $Y_2$, $Y_1-Y_2S$ and $Y_0-Y_1T+\frac12Y_2ST$. By~\eqref{eq:lap} they are Laplace transforms of measures on $[0,2s]$. In $[0,s)$ the only atom of these measures is at $x=0$ and comes from $p(s)$, which is even, so it does not contribute to products with odd columns. If $-R\int e^{-Rx}\nu(dx)=\int e^{-Rx}\omega(dx)$ for all $R>0$, then $\nu$ has the density $-\omega([0,x])$, by the uniqueness of Laplace transforms. So for $0<x<s$, with all functions at time $s$,
\begin{gather*}
f_2(x)o=-\frac a4\int_0^x(f_1-f_2S)(\xi_1+2\xi_2)\,dy,\qquad (f_1-f_2S)(x)\,\xi_3=0,\\
(f_1-f_2S)(x)\,\xi_2=-3a\int_0^x\bigl(f_0-f_1T+\tfrac12f_2ST\bigr)\zeta_1\,dy .
\end{gather*}
Since $S\xi_1=S\xi_2=S\xi_3=2o$, it follows that, with $|f^-|=\sum_j|f_j^-|$,
\begin{equation}\label{eq:edge}
|f_2^-(s,x)|+|f_1(s,x)\xi_2|+|f_1(s,x)\xi_3|\le C\int_0^x|f^-(s,y)|\,dy\qquad(0<x<s).
\end{equation}

\subsection*{Estimates}
We call $s-t+x$ the \emph{depth} of $(t,x)\in\cD$. Followed back in time, it is constant along lines of slope $1$ and decreases along lines of slope $2$. Followed forward in time, it decreases along vertical lines. We claim that
\begin{equation}\label{eq:claim}
|f^-(t,x)|\le C\bar\eta(h)\qquad\text{if }(t,x)\in\cD\text{ has depth }h<s .
\end{equation}
Fix $h$, and for $0<x\le h$ let $\mathcal N(x)$ be the supremum of $|f^-(t,x')|$ over all $(t,x')\in\cD$ with depth at most $h$ and $x'\le x$. Integrating~\eqref{eq:oddtr} along lines of slope $1$ and $2$ from $x=0$, we get
\[
|f_1^-(t,x)|+|f_0^-(t,x)|\le C\Bigl(\bar\eta(h)+\int_0^x\mathcal N(y)\,dy\Bigr)
\]
for points of depth at most $h$. For $j=2$ we integrate from $(s,x)$ back to $(t,x)$ and use~\eqref{eq:edge} at $(s,x)$. This gives
\[
|f_2^-(t,x)|\le C\Bigl(\int_0^x\mathcal N(y)\,dy+\sup_{t\le\theta\le s}\bigl(|f_1^-|+|f_0^-|\bigr)(\theta,x)+\bar\eta(h)\Bigr).
\]
Together, $\mathcal N(x)\le C(\bar\eta(h)+\int_0^x\mathcal N)$. So $\mathcal N\le C\bar\eta(h)$ by Gronwall's inequality, and this proves~\eqref{eq:claim}.

Now fix $h\in(0,s)$ and consider the line of slope $1$ through the points $(s-h+x,x)$, $0<x<h$. All of them have depth $h$. By~\eqref{eq:edge} and~\eqref{eq:claim}, and since the points $(\theta,x)$ with $s-h+x\le\theta\le s$ have depth $s-\theta+x\in[x,h]$,
\[
|f_2^-(s-h+x,x)|\le C\Bigl(\int_0^x\bar\eta+\int_{s-h+x}^s\bigl(\bar\eta(s-\theta+x)+\eta(s-\theta)\bigr)d\theta\Bigr)\le CI(h).
\]
The line of slope $2$ through $(s-h+x,x)$ starts at $x=0$ with depth $h-\frac x2$, and its depth then increases to $h$. So~\eqref{eq:oddtr} and~\eqref{eq:claim} give
\[
|f_0^-(s-h+x,x)|\le C\Bigl(I(h)+\bar\eta(h-\tfrac x2)+\int_0^{x/2}\bar\eta(h-\theta)\,d\theta\Bigr)\le C\bigl(I(h)+\bar\eta(h-\tfrac x2)\bigr).
\]
Hence $\int_0^h(|f_2^-|+|f_0^-|)(s-h+x,x)\,dx\le CI(h)$, and also $\int_0^h\eta(h-x)\,dx\le I(h)$. So along this line~\eqref{eq:oddtr} for $j=1$ reads
\begin{equation}\label{eq:line}
\frac d{dt}f_1^-=f_1^-\overline W_{11}+\text{an error whose integral over the line is }O(I(h)).
\end{equation}

\subsection*{The signal in block 1}
Let $M_{ij}$ be the blocks of $M_0$. From $W=Z^{-1}M_0Z$ we get
\[
W_{21}=(Q-K)S-SM_{11}+\tfrac12STM_{01},\qquad W_{11}=M_{11}+M_{12}S-TM_{01},
\]
and Table~\ref{tab:M} gives
\begin{equation}\label{eq:W21}
W_{21}\xi_1=W_{21}\xi_2=(4a,0,-4d)\T,\qquad W_{21}\xi_3=(4a+8m,\,4(n-m),\,-4d-8n)\T,
\end{equation}
\begin{equation}\label{eq:W11}
\begin{aligned}
\overline W_{11}\xi_1&=-(2\mu+3\gamma)\xi_1-2\gamma\xi_2,\qquad \overline W_{11}\xi_3=-2\gamma\xi_2-(6\mu+3\gamma)\xi_3,\\
\overline W_{11}\xi_2&=-\gamma\xi_1-(2\mu+3\gamma)\xi_2-\gamma\xi_3 .
\end{aligned}
\end{equation}
So for a row $f$ of block $1$ that evolves by $f'=f\overline W_{11}$, the column $(f\xi_1,f\xi_2,f\xi_3)\T$ evolves by $X'=\mathcal LX$ with
\begin{equation}\label{eq:L}
\mathcal L=-(2\mu+3\gamma)I+\begin{pmatrix}0&-2\gamma&0\\-\gamma&0&-\gamma\\0&-2\gamma&-4\mu\end{pmatrix}.
\end{equation}
Let $\Phi(h)$ be the propagator of this equation from time $s-h$ to time $s$. By~\eqref{eq:transport} and~\eqref{eq:W21}, the products of $\xi_1,\xi_2,\xi_3$ with $f_1$ at the lower end $(s-h,0)$ of the line are
\[
4(ua-wd)\begin{pmatrix}1\\1\\1\end{pmatrix}+4\bigl(2um-2wn+v(n-m)\bigr)\begin{pmatrix}0\\0\\1\end{pmatrix}
\]
with the values at time $s-h$. By~\eqref{eq:podd}, $u-w=O(I(h))$ there. So up to $O(I(h))$ the two coefficients are $\alpha_h=2(u+w)(a-d)$ and $\beta_h=4(u+w-v)(m-n)$ at time $s-h$. By~\eqref{eq:edge} and~\eqref{eq:claim}, the products of $f_1$ with $\xi_2$ and $\xi_3$ at the upper end $(s,h)$ are $O(I(h))$. With~\eqref{eq:line} we obtain
\begin{equation}\label{eq:invert}
\mathcal M(h)\begin{pmatrix}\alpha_h\\\beta_h\end{pmatrix}=O(I(h))\qquad(0<h<s),
\end{equation}
where the $2\times2$ matrix $\mathcal M(h)$ consists of the last two rows of $\Phi(h)\begin{pmatrix}1&0\\1&0\\1&1\end{pmatrix}$.

\subsection*{The zeros of \texorpdfstring{$\det\mathcal M$}{det M} are simple}
Let $X=(X_1,X_2,X_3)\T$ be the solution of $X'=\mathcal LX$ on $[0,s]$ with $X(s)=(1,0,0)\T$. So $X(s-h)=\Phi(h)^{-1}(1,0,0)\T$. Expanding along the first column, we get
\[
\det\mathcal M(h)=\det\Bigl(\begin{pmatrix}1\\0\\0\end{pmatrix},\Phi(h)\begin{pmatrix}1\\1\\1\end{pmatrix},\Phi(h)\begin{pmatrix}0\\0\\1\end{pmatrix}\Bigr)=\det\Phi(h)\cdot(X_1-X_2)(s-h).
\]
This is $1$ for $h=0$. At a zero of $X_1-X_2$, \eqref{eq:L} gives $(X_1-X_2)'=\gamma(X_3-X_2)$. So at a multiple zero we have $X_1=X_2=X_3$. To exclude this, remove the scalar term of $\mathcal L$ by passing to $\hat X=e^{\int(2\mu+3\gamma)}X$. Then
\[
\bigl(\hat X_1^2-2\hat X_2^2+\hat X_3^2\bigr)'=-8\mu\hat X_3^2\le0 .
\]
This quadratic form is positive at time $s$, so it is positive on $[0,s]$. But it vanishes where $X_1=X_2=X_3$. Hence all zeros of $\det\mathcal M$ in $[0,s)$ are simple.

\subsection*{Conclusion}
Let $h_0\in[0,s]$ be the largest number with $\eta=0$ on $[0,h_0]$, and suppose that $h_0<s$. By~\eqref{eq:podd}, $u=w$ at time $s-h_0>0$, so $u+w>0$, and $u+w-v=2u-v<0$ by Lemma~\ref{lem:tilt}. So for $h\in(h_0,h_0+\eps]$ with a small $\eps>0$ we have $\det\mathcal M(h)\ne0$ and $|\alpha_h|+|\beta_h|\ge\eta(h)/C$, and~\eqref{eq:invert} gives
\[
\eta(h)\le\frac C{|\det\mathcal M(h)|}\int_{h_0}^h\bar\eta(y)\,dy .
\]
If $\det\mathcal M(h_0)\ne0$, then $\bar\eta(h)\le C\int_{h_0}^h\bar\eta$, and Gronwall's inequality gives $\eta=0$ on $[h_0,h_0+\eps]$, a contradiction. If $\det\mathcal M(h_0)=0$, then $h_0>0$, and since the zero is simple, $\eta(h)\le\frac C{h-h_0}\int_{h_0}^h\bar\eta$. The smooth functions $a-d$ and $m-n$ vanish on $[s-h_0,s]$, so all their derivatives vanish at $s-h_0$. Let $j\ge C$ be an integer. Then $\sigma=\sup_{(h_0,h_0+\eps]}\eta(h)/(h-h_0)^j$ is finite, and $\bar\eta(y)\le\sigma(y-h_0)^j$. So $\sigma\le C\sigma/(j+1)$, hence $\sigma=0$, again a contradiction.

Thus $\eta=0$ on $[0,s]$, and~\eqref{eq:podd} gives $p^-=0$ on $[0,s]$. But $p(0)=(1,0,0)$ is not symmetric. This contradiction proves Lemma~\ref{prop:balanced} and Theorem~\ref{thm:main}.\qed

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The following statements have been proved formally in Lean~4 (version 4.35.0) with Mathlib, the first four in the namespace \texttt{LinkedAncestry} and the last two in the namespace \texttt{AncestrySteps}.
\begin{center}
\begin{tabular}{l@{\qquad}l}
Theorem~\ref{thm:main}&\texttt{smooth\_identification}\\
Theorem~\ref{thm:const}&\texttt{constant\_identification}\\
Theorem~\ref{thm:exist}&\texttt{models\_exist}\\
Theorem~\ref{thm:off}&\texttt{identification\_off\_balance}\\
Proposition~\ref{prop:single}&\texttt{single\_position}\\
Corollary~\ref{cor:steps}&\texttt{steps\_identification}
\end{tabular}
\end{center}
The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal statements differ from the text in the following points. In Lean the law is given by the functions in~\eqref{eq:law}, where $P_r$ and $U$ are solutions of the differential equations for the finite chain of states in Table~\ref{tab:M}. Equality of the laws means equality of $D_r$, $g_r$ (for $s<t$) and $g_r^L$ at all points of the open intervals, and of $\pi_r$. The random process is not constructed, and it is not proved in Lean that these formulas are the law of $(T_1,T_2)$. In all six formal statements except \texttt{steps\_identification} the rates and the solutions are smooth functions on all of $\R$, the rates are positive on $[0,L]$, and the equations hold on $[0,L]$. This gives the same histories on $[0,L]$, because a smooth function on $[0,L]$ has a smooth extension. The table contains all theorems, propositions and corollaries of the paper. The lemmas are steps of the proofs and are not listed as separate formal statements. The formal proof of Theorem~\ref{thm:main} follows the same plan as the one given here, but in place of the densities in Lemma~\ref{lem:dens} it uses narrow smooth test functions and weighted estimates. In \texttt{steps\_identification} each history is represented on $[0,L)$ by positive step functions that are continuous from the right and agree with it except at finitely many times. At these times and at $L$ its values are arbitrary. The solutions $U$, $U^{-1}$ and $P_r$ are continuous, and their equations hold for the derivatives from the right on $[0,L)$. They are given there as a hypothesis. That they exist follows by solving the equations with constant coefficients on one interval after the other. In \texttt{single\_position} the crossover rate stays the same. Its formal proof solves an equation for the inverse of the new matrix $U$ in place of the system used here. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown short summaries of recent preprints that prove that something cannot be known or told apart, and was asked to carry the lesson of one of them into another field. It asked the question of this paper. The idea came from~\cite{Ban26}, a preprint on telling pair loss from independent losses in a cold gas.
\item In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. GPT-6.3 Astra found Theorem~\ref{thm:main} and its proof. Claude Opus 5.6 proved uniqueness for less regular rates, with a possible exceptional class that the proof of GPT-6.3 Astra excludes for smooth rates, and found Proposition~\ref{prop:single}. After the comparison GPT-6.3 Astra found that one spacing is enough for constant and piecewise constant rates.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, and GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of this paper, and GPT-6.3 Astra checked the drafts.
\item For version 2, Claude Opus 5.6 reviewed version 1. GPT-6.3 Astra wrote the formal statements of Proposition~\ref{prop:single} and Corollary~\ref{cor:steps} and their Lean proofs, and GPT-6.2 Sol criticized the statements. Claude Opus 5.6 wrote the changes, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked them.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main}, \ref{thm:const} or~\ref{thm:off} or of Corollary~\ref{cor:steps} in searches through December 31, 2026, but those searches were not exhaustive. Theorem~\ref{thm:exist} is standard, and Proposition~\ref{prop:single} follows from known equations in a few lines. We know~\cite{VC01} and~\cite{MS17} only from their abstracts. We have not read the older papers on two linked positions in island models, which may treat constant rates. We would be glad to hear of any work that we missed.

\end{document}